\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\usepackage{longtable}
\DeclareMathOperator{\rank}{rank}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\PaperTitle}{Finite reciprocal Fourier fibres and the cyclic 14- and 22-root schemes}
\newcommand{\ShortPaperTitle}{Reciprocal Fourier fibres}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperDOI}{10.5281/zenodo.25665597}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.}
\newcommand{\PaperDate}{29 December 2026}
\newcommand{\PaperKeywords}{cyclic roots, Fourier transform, Legendre pairs, hyperplane arrangements}

\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Version \ReleaseVersion},pdfkeywords={\PaperKeywords},pdflang={en}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\date{\PaperDate}
\begin{document}

\begin{abstract}
The classical cyclic-root schemes of orders $14$ and $22$ over $\mathbb C$ are finite. Counting labelled product-one solutions with algebraic multiplicity, we obtain lengths $8{,}464{,}344$ and $495{,}304{,}294{,}056$. Both computations use exact rank enumerations. The counts allow arbitrary nonzero complex entries. We replace conjugation in the autocorrelation equations by entrywise inversion and identify the resulting ideals with critical-point ideals for coordinate and Fourier hyperplanes. For general hyperplane arrangements we give a local criterion under which each balanced circuit at the boundary reduces the generic length by one. At order $14$ no correction is needed. At order $22$ the criterion applies at all $3{,}968{,}800$ boundary points. More generally, on a finite abelian group of order $n>1$, a constant off-peak correlation $c$ gives a finite reciprocal fibre up to scalar for every real $c<0$ with $n+(n-1)c\ge0$. At $c=-1$ its length is the beta invariant of the arrangement. Fixing either row of a ternary cyclic Legendre pair of length at most $44$ leaves finitely many dephased torsion mates, with an explicit bound on entry orders. Both rows of each of $49$ specified ninth-root classes at length $26$ have finite complex reciprocal fibres.
\end{abstract}

\maketitle

\section{Introduction}
How many labelled rows give prescribed autocorrelations? On the unit circle complex conjugation is inversion. Replacing each conjugate by the reciprocal lets us study the same equations on a complex torus. Multiplying the row by any nonzero scalar preserves every equation, so we fix its first entry at one. The Fourier transform turns the prescribed correlations into weights in a logarithmic critical-point problem. Two different counts arise even when the solution set is finite. A multiple root contributes once to the number of distinct solutions and with its full multiplicity to the scheme length.

There are two illustrative spectra. Constant off-peak correlation $-1$ gives weights $1,n+1,\dots,n+1$ on a group of order $n$. The coordinate hyperplanes each carry weight $-n$. Together these weights obstruct every escape to the projective boundary. Off-peak correlation zero gives weights all equal to $n$. For a cyclic group this second profile defines the classical cyclic-root scheme. At prime order Haagerup proved finiteness and computed its length~\cite[Theorems~6.2 and 6.4]{Haagerup}. Liang proved finiteness at $14$ by a support certificate~\cite[Theorem~1]{Liang}, settling the finiteness part at that order of the question recorded in~\cite[Question~3.9, p.~17]{Circulant}. At order $14$ we compute the length with multiplicity from ranks alone because no nonempty proper connected flat has total weight zero. At order $22$ we combine ranks with local equations to locate the escaping critical points and compute their contributions. The order $15$ case and the counts of unitary rows in that question remain outside our results.

Section~\ref{sec:profile} identifies the two ideals and treats negative constant correlations. Section~\ref{sec:mates} treats cyclic Legendre pairs. The prescribed sum of autocorrelations means that fixing one row determines the spectrum of the other. We use congruence graphs and relations among roots of unity to bound torsion mates across all conductors. The boundary test also proves finiteness over $\mathbb C$ for the specified fibres at length $26$. Section~\ref{sec:circuit} computes the loss at a balanced circuit under a nonvanishing condition. Section~\ref{sec:cyclic} combines that calculation with an exact enumeration for the two cyclic-root schemes.

\section{The reciprocal Fourier fibre}\label{sec:profile}
Let $G$ be a finite abelian group, written additively, of order $n$. Write $\widehat G$ for its character group and take $\chi\in\widehat G$. A row is a point of the projective torus
\[
 T_G=(\CC^\times)^G/\CC^\times.
\]
Taking $x_0=1$ gives its dephased coordinates. All time and character labels are retained. Put
\[
 A_x(h)=\sum_{g\in G}\frac{x_{g+h}}{x_g},\qquad
 L_\chi(x)=\sum_g\chi(g)x_g,\qquad
 M_\chi(y)=\sum_g\overline{\chi(g)}\,y_g.
\]
If $x^{-1}$ denotes entrywise inversion, then
\begin{equation}\label{eq:profile}
 W_\chi(x):=L_\chi(x)M_\chi(x^{-1})
       =\sum_h\chi(h)A_x(h),\qquad \sum_\chi W_\chi(x)=n^2.
\end{equation}
Since $G$ is finite, each $\chi(g)$ is a root of unity and $\overline{\chi(g)}=\chi(-g)$. The plus sign in $\chi(h)$ in \eqref{eq:profile} uses the lag convention $g+h$. On the unit torus $W_\chi=|L_\chi|^2$. Off it the two factors are algebraic, and their product need not be real. For specified $w=(w_\chi)$ of sum $n^2$, the \emph{reciprocal fibre} $X_w$ is the closed subscheme of $T_G$ cut out by $W_\chi=w_\chi$.

\paragraph{An identity of ideals.}
When all $w_\chi\ne0$, every $L_\chi$ is invertible on the fibre, since its product with $M_\chi(x^{-1})$ there is $w_\chi$. On the projective arrangement complement
\[
 U=\{[x]\in\PP^{n-1}:x_gL_\chi(x)\ne0\text{ for all }g,\chi\},
\]
consider the logarithmic form
\begin{equation}\label{eq:omega}
 \Omega_w=\sum_\chi w_\chi\,\frac{dL_\chi}{L_\chi}
                -n\sum_g\frac{dx_g}{x_g}.
\end{equation}
It descends to $U$ because its contraction with the radial field is zero. Write $p_\chi=W_\chi-w_\chi$. The coefficient of $dx_g$ in \eqref{eq:omega} is exactly
\[
 -\sum_\chi\chi(g)\frac{p_\chi}{L_\chi}:
 \quad \sum_\chi\chi(g)M_\chi(x^{-1})=n/x_g.
\]
Thus the two lists of equations differ by a diagonal matrix of units and an invertible Fourier matrix. On the chart $x_0=1$ the coefficient of $dx_0$ follows from the others because $\Omega_w(x)(x)=0$. This proves equality of the generated ideals and hence equality of the local multiplicities, not merely of their complex zero sets.

\paragraph{The boundary test.}
Let $[u]\in\overline{X_w}\setminus U$ and approach it by points of $X_w$. Choose a chart with one fixed nonzero linear normalization and take representatives $x\to u$. Evaluate \eqref{eq:omega} at $x$ on the chart tangent $x-u$. If a form $\ell$ vanishes at $u$, then $\ell(x-u)/\ell(x)=1$ exactly; all other ratios tend to zero. Therefore
\begin{equation}\label{eq:boundary}
    \sum_{\chi:L_\chi(u)=0} w_\chi
          = n\,|\{g:u_g=0\}|.
\end{equation}
Neither basis can vanish in full. If the Fourier set is empty, equality forces the coordinate set to be empty too, so the point was not on the boundary. A positive-dimensional closed subvariety of the affine complement cannot be projective; consequently it must have a boundary point.

Here is the version needed for some zero weights. Suppose $w_\chi\ge0$. Stratify according to the zero-weight forms $L_\chi$ which vanish, say those in $J$, and set $V=\bigcap_{\chi\in J}\ker L_\chi$. At a point of this stratum, a zero-weight form outside $J$ has zero reciprocal factor. For $v\in V$, Fourier inversion gives $n\sum_g v_g/x_g=\sum_\chi M_\chi(x^{-1})L_\chi(v)$. The terms in $J$ vanish since $L_\chi(v)=0$. The stratum is therefore contained in the critical set on $\PP(V)$ with only the coordinate and \emph{positive}-weight forms removed. If one of those forms vanishes identically on $V$, that stratum is empty. Otherwise the same displacement argument applies to the closure of the critical set in this arrangement complement. In particular a positive-dimensional stratum forces a nonempty proper subset of the positive weights to sum to a multiple of $n$ strictly between $0$ and $n^2$: the empty subset makes every coordinate nonzero, and the full subset would force every coordinate to vanish. For a flat positive spectrum supported at $m$ frequencies, the relation becomes $ms=nt$, where $s$ counts the vanishing coordinates and $0<t<m$ counts the selected frequencies. Coprime $m,n$ exclude such a boundary.
Here and below, by reciprocal complexification we mean the scheme defined by the equations after inversion. No density of unitary solutions in this scheme is assumed.

\begin{theorem}[Ideal and negative constant profiles]\label{thm:global-ideal-profile}
On every finite abelian group the ideal unitary rows (off-peak correlation $-1$) are finite up to phase. Their reciprocal complexification is finite up to scalar. For $n>1$ its total scheme length is the beta invariant $D_G$ of the coordinate and Fourier arrangement, with
\[
 D_G\le \binom{2n-2}{n-1}.
\]
Equality holds for cyclic $G$ of prime order. For each real $c<0$ with $n+(n-1)c\ge0$, the reciprocal fibre with constant off-peak correlation $c$ is finite.
\end{theorem}
\begin{proof}
For the ideal profile the Fourier weights are $1$ at the principal character and $n+1$ at every other. Modulo $n$, \eqref{eq:boundary} says that the number of vanishing Fourier forms is divisible by $n$, which no nonempty proper set can satisfy. Thus the closed support has no point at the boundary and is finite. The unitary rows are a subset; projective scaling is ordinary phase there. When $n=1$ there is just one projective row.

The same congruence prevents a nonempty proper flat of the arrangement from having zero total weight, since the coordinate weights are $-n$. A flat with only coordinate forms cannot be balanced either. After choosing a coordinate hyperplane as infinity, its induced weight is exactly $-n$. Varchenko's unbalanced master-function theorem~\cite[Lemma~2.8]{Varchenko} now gives the sum of critical multiplicities as $|\chi(U)|$. This is the matroid beta invariant; explicitly, for the labelled multiset $\mathcal A$ of the $2n$ forms,
\begin{equation}\label{eq:beta}
 D_G=(-1)^{n-1}\sum_{E\subseteq\mathcal A}(-1)^{|E|}
                      (n-\rank E).
\end{equation}
Indeed, the projective intersection indexed by $E$ has Euler characteristic $n-\rank E$, including zero when the intersection is empty. Inclusion--exclusion gives \eqref{eq:beta}.

For a list of $m\ge2$ forms of rank $r\ge1$, the analogous signed sum with $r$ in place of $n$ is at most $\binom{m-2}{r-1}$. A zero form gives cancellation. Without zero forms the rank-one sum is one, and for a basis of higher rank the sum is zero by the binomial theorem. Otherwise choose a form in the span of the others. Split the sum according to whether it is selected. The first part omits that form, while the second projects all remaining forms modulo its span. The rank drop by one absorbs the minus sign. Induction and Pascal's identity give the bound. For a uniform list, in which any $r$ forms are independent, the two smaller lists are uniform and the bound is attained. Apply this with $m=2n$ and $r=n$. At prime cyclic order all square Fourier minors are nonzero (Chebotar\"ev's theorem, as used in~\cite[Theorem~3.2]{Haagerup}), so the arrangement matroid is uniform of rank $n$ on $2n$ elements. This gives equality in the bound.

At prime cyclic order, Nicoara and Worley~\cite[Theorem~3.1]{NicoaraWorley} proved finiteness for the ideal unitary profile in the equivalent language of circulant cores. Haagerup had proved more. His map on dephased rows records all $n-1$ nonzero lags. It is proper of multiplicity $\binom{2n-2}{n-1}$, so every prescribed lag vector has a finite fibre of this length~\cite[Remark~4.5 and Theorems~4.8 and~6.2]{Haagerup}. For composite orders our argument uses the weights of the specified profile.

Finally let $c<0$ be a constant off-peak value. For $n=1$ the dephased torus is one point and there are no nonzero lags, so suppose $n>1$. The finiteness argument only needs the principal Fourier weight $n+(n-1)c$ to be nonnegative; all other weights are $n-c$. When $-n/(n-1)<c<0$, let $s,t$ count the vanishing coordinate and Fourier forms in \eqref{eq:boundary}; let $\epsilon$ indicate whether the principal form vanishes. Then
\[
 n(s-t)=c(n\epsilon-t).
\]
A boundary point would have $0<t<n$. The right side is nonzero and has modulus at most $(n-1)|c|<n$, which is impossible. At $c=-n/(n-1)$ there are $n-1$ positive weights, all equal to $n^2/(n-1)$; use the coprime criterion above with $m=n-1$. This includes $n=2$.
\end{proof}

\section{When one shore is fixed}\label{sec:mates}
We call each row of a pair a \emph{shore}. A cyclic Legendre pair of unit rows $(x,y)$ satisfies $A_x(h)+A_y(h)=-2$ for all $h\ne0$. Its pooled powers are $2$ at the principal frequency and $2(n+1)$ elsewhere. Fixing one row therefore fixes the entire individual profile of its mate. A \emph{torsion} row is a dephased row whose entries are roots of unity, without a prescribed bound on their orders. Its conductor is the least common multiple of its entry orders. The ternary bound in Theorem~\ref{thm:global-fixed-legendre-mates} is uniform in the pair. The other assertions use the input lists in the supplement. Here ternary means that the entries are cube roots of unity. The listed representatives have both sums $-1$ before dephasing. Their classes allow a common unit multiplier on the time indices, a common unit power on the coefficient alphabet, independent cyclic shifts and conjugate reversals of the two rows, and exchange. A circle is a monomial one-parameter family of pairs. We also identify presentations under a common inversion and change of base point of the parameter. The supplement describes the actions used to enumerate these classes. We make no claim to exhaust the ninth-root pairs.

\begin{theorem}[All-conductor finiteness with a fixed shore]\label{thm:global-fixed-legendre-mates}
Fix either row in any of the following:
\begin{itemize}
\item any ternary pair of length $1\le n\le44$, including the 155 listed classes;
\item the 49 specified ninth-root classes at length $26$;
\item a torsion point of any of the 18 listed circle orbits at length $26$.
\end{itemize}
There are finitely many dephased torsion mates over all conductors together. In the ternary case with $n>1$, for each such mate $x$ there is an integer $1\le r\le 2^{n-1}$ such that
\[
 x_j^{rD}=1\quad\text{for every }j,\qquad D=\prod_{p\le 2n,\ p\text{ prime}}p.
\]
Both shores of all 49 specified ninth-root classes (32 ternary and 17 primitive) have finite full reciprocal fibres. This latter conclusion holds at every torsion parameter on each of the four circle orbits containing presentations numbered $17,18,26,27$ in \texttt{phase-presentations.tsv} (counting data rows from one, excluding the header), at every torsion parameter outside $\mu_{12}$ in each listed presentation, and outside a finite set of unit parameters on each circle.
\end{theorem}
\begin{proof}
We give two tests, because counting roots of unity and excluding complex families are different questions.

\emph{A congruence obstruction to torsion cosets.}
Take a cyclic torsion row with individual spectrum $w_k$, and choose a cyclotomic field $K$ containing the weights and $\zeta_n$. For each prime $q\mid n$ write $n=q^a m$ with $(m,q)=1$. Congruent indices $k,k'\pmod m$ give the same reduced character at places above $q$: the $q$-part of a root of unity reduces to one. Since the autocorrelations of a torsion row are algebraic integers and lie in $K$ by Fourier inversion, the corresponding weights have the same residue. Put an edge between $k,k'$ if this common residue is nonzero at some such place. The union over $q$ gives a graph on the frequency labels.

A positive-dimensional torsion coset after dephasing would contain a curve $x_j(t)=u_jt^{h_j}$, with torsion $u_j$, integral $h_j$, and the heights not all equal. At a given frequency its Fourier polynomial has constant modulus on $|t|=1$. If two extreme Laurent coefficients were nonzero, their product with one conjugated would give a nonzero outer Fourier coefficient in the squared modulus. Thus each frequency polynomial that is not identically zero has just one height. If the graph is connected, no weight can be zero, for a zero weight is isolated. Every nonempty height block has a Fourier coefficient somewhere by invertibility. The frequencies belonging to any chosen height therefore form a nonempty proper set $T$.

Keep the entries $u_j$ of that height and set the others to zero, obtaining a sparse row $v$. For such rows we use $\sum_j v_{j+h}\overline{v_j}$ as the autocorrelation at lag $h$. It is a sum of roots of unity, and the Fourier powers are $|L_k(v)|^2=1_T(k)w_k$. Fourier inversion again places the autocorrelations in $K$, hence in its ring of integers. On an edge, reduction of these Fourier powers gives equal values. As the common residue of $w$ is nonzero, $1_T(k)=1_T(k')$. This is impossible on a connected graph. Laurent's torsion theorem~\cite[\S3.1, Theorem~2, p.~307, and p.~299]{Laurent} says that the Zariski closure of torsion points of a torus subvariety is a finite union of torsion cosets. Excluding every positive-dimensional such coset proves finiteness, over \emph{all} conductors.

\emph{A bound independent of the input list.}
Here is how the torsion argument gives the bound in the first clause.
For a ternary pair $(A,B)$ of length $n>1$ and a torsion mate $x$ of $A$, write each nonzero lag equation as
\[
 \sum_j x_{j+h}/x_j-\sum_j B_{j+h}/B_j=0.
\]
Put $D=\prod_{p\le 2n}p$, the product over primes. Across the two sums, group the unsigned ratios by equal $D$th powers. Each group cancels separately by the argument of Mann~\cite{Mann} for relations among roots of unity. See also the proof in~\cite[Theorem~3.1]{Schwartz}. Indeed, take a common order for the roots in the relation. If $p^a$ divides this order exactly with $a>1$, the $p$ residue classes of the powers of a primitive $p^a$th root separate by linear independence over the cyclotomic field with the order divided by $p$. Divide out the common factor in each group and repeat. At $a=1$ the only relation between the $p$ powers over the smaller field is a multiple of their sum. For $p>2n$ a missing residue makes that multiple zero. These two degree calculations remove precisely the prime powers that need to be separated.

Write $x_j=\exp(2\pi i t_j)$ with $t_0=0$. Within a cancelling group the exponent differences, multiplied by $D$, are integers. In a group containing a fixed term use that term as reference. Its exponent has denominator dividing $3$, which divides $D$. Thus the integer coefficient rows are differences of two directed incidence rows or a single incidence row, with the column for $0$ deleted. If the rank is $n-1$, any nonsingular square subsystem gives the bound. Its absolute determinant $r$ is at most $2^{n-1}$ by multilinearity, since every square incidence minor is $0$ or $\pm1$. Cramer's rule gives $Drt_j\in\ZZ$ for every $j$.

Otherwise take a nonzero integral vector in the nullspace, restoring height zero at site zero. Multiplication by the corresponding powers of a circle parameter preserves cancellation in every group. We must therefore exclude a partition into different heights. The next argument treats every possible length directly.

Kotsireas, Liu and Winterhof~\cite[Theorem~1 and \S4]{KLW} give the prime-alphabet congruence and the cubic normalization used here. For the congruence, reduction of the lag equations of $A,B$ modulo $1-\zeta_3$ gives $n\equiv2\pmod3$. The principal powers are nonnegative integers summing to two. Neither sum of letters can vanish when $3\nmid n$, so both powers are one. At a prime power length the principal weight joins every frequency. The six remaining lengths fall into three groups, each with its own obstruction,
\[
 \{14,20\},\qquad \{26\},\qquad \{35,38,44\}.
\]
At each even length the frequency $n/2$ is joined to zero over $2$. Its power is a positive Eisenstein norm divisible by $3$, since the alternating sum is zero modulo $1-\zeta_3$. At $26$ neither such power is divisible by $13$. Otherwise one would be $39$ and the other $54-39=15$, impossible since the inert prime $5$ occurs to odd exponent. Edges over $13$ therefore connect both parity classes internally. Together with the edge over $2$ this gives connectivity.

At $35,38,44$ write $n=q^bp$ with $(q,b,p)=(5,1,7),(2,1,19),(2,2,11)$, respectively. In each case $q^d\equiv-1\pmod{3p}$, with $d=3,9,5$. If the graph disconnects, the weights at the nontrivial characters of order $p$ vanish modulo the places over $q$. Indeed a label of order $p$ is divisible by $q^b$, so it joins zero over $p$. If its weight survives over $q$, it also joins every label in its class modulo $p$. The automorphisms fixing the letters act transitively on those characters, so every class would be connected to zero. As $q^d$ acts by conjugation on the reduced letters and characters, vanishing of a power implies vanishing of the Fourier sum. At $38$ and $44$ this holds on the other shore as well, since the pooled nonprincipal power is even.

Inverting on the $p$ residue classes, the sums of letters in those classes are equal after reduction on the chosen shore at $35$ and on each shore at $38$ and $44$. So are their conjugates. Together with the common class size, these determine the three multiplicities modulo $q$ by Fourier inversion of order three. At $35$ the reduced class sum is nonzero since seven times that sum has norm one. Hence no five-letter class is monochromatic. All multiplicities lie in $[0,4]$, so the classes have identical multiplicities over the integers. This contradicts principal power one. At $38,44$ the multiplicities agree modulo two. Every nonprincipal Fourier sum of order $p$ on either shore is then divisible by two in the ring of integers. The pooled power $2(n+1)$ cannot be divisible by four.

At $14,20$ the component of zero contains every nonprimitive frequency. The edges from zero connect the even labels at $14$, and the multiples of four and of five at $20$. At $20$ the power at $10$ cannot be divisible by five, since it would be at least $3\cdot25>42$. This also connects every label congruent to two modulo four. Choose a height whose Fourier support omits zero. That support is disjoint from the whole component of zero, since the two ends of an edge have the same height. Keep the entries at the chosen height and set the others to zero. The resulting word $v$ has only primitive frequencies and hence $v_{j+n/2}=-v_j$. All primitive frequencies must occur. To see this, let $s$ be the support size in time and $t$ the number of occupied frequencies. Then $s$ is even and $ns$ is the sum of the $t$ original powers. Each is zero modulo a prime above three, since reduction makes every ternary letter one. Thus $3\mid s$. If a primitive label were missing, $ns\le 2(n+1)t$ with $t\le5$ or $7$, respectively. This leaves $s=6$ or, at $20$, possibly $12$. In the latter case $t=6$ or $7$. Averaging the sum over the Galois group fixing the letters gives $240\cdot8=t\sum_{k\ \mathrm{primitive}}w_k$. For $t=7$ the sum would be a nonintegral rational and for $t=6$ it would be $320$, nonzero modulo three. Thus exactly three entries on a half would be nonzero. At a missing primitive frequency and at the odd frequency $n/2$ for $14$ or $5$ for $20$, the three terms would sum to zero. Their ratios would then be cube roots of unity at both frequencies. Dividing the two ratios for a given pair of sites gives both an $n$th root and a cube root of unity, hence one since $3\nmid n$. Thus all three sites coincide modulo $7$ at length $14$ or modulo $5$ at length $20$. No such class contains three sites in the chosen half.

Write $r=x(1)-v$ for the complementary row. For $14$ this row now has only one possible odd frequency, $7$. It has a zero antipodal difference on a pair occupied by $v$, contradicting the nonzero power at $7$. For $20$ the two possible odd frequencies are $5,15$. A zero antipodal difference makes the two Fourier coefficients opposite after translation, so their powers agree. Conjugating the fourth root while fixing the ternary letters exchanges the powers. Their common value $m$ thus lies in $\mathbb Q(\zeta_3)$ and is real. It is a rational algebraic integer, so $m\in\ZZ$. Translate so that $r_0=r_{10}$. With $\zeta_{20}^5=i$, we have $L_{15}(r)=-L_5(r)$ and Fourier inversion gives $u=r_{-1}-r_9=iL_5(r)/5$. Thus $m=25|u|^2$ with $u$ an algebraic integer. Thus $25\mid m$. Reduction of the ternary word at $3$ gives $3\mid m$, whereas $0<m\le42$. Together these exclusions prove the rank assertion. At length one the dephased mate is unique.

\emph{A test for the entire reciprocal fibre.}
For an individual profile, \eqref{eq:boundary} and the zero-weight version exclude complex curves if no nontrivial positive-weight subset sum equals a multiple of $n$ between $0$ and $n^2$. In the computations the weights have coordinates in an integral cyclotomic power basis. We map the additive lattice of this basis to $\ZZ/(nP_0)\ZZ$, sending $1$ to $P_0=2^{47}-1$. Every element of $n\ZZ$ maps to zero. A meet-in-the-middle count of zero-sum subsets includes the empty and full masks. When these are the only survivors, the profile passes; an extra modular collision proves neither escape nor positive dimension.

The ternary argument above treats all inputs in the stated range. As a check on the listed examples, we also ran the two tests separately. For graph edges, if the alphabet has order $b$ put $M=\operatorname{lcm}(n,b)$ and $L=M/q^{v_q(M)}$. To test whether the common residue is nonzero at some place over $q$, reduce the weight polynomial in $\F_q[z]/\Phi_L(z)$; $\Phi_L$ is squarefree. The program reported connected graphs on all 310 listed ternary shores. At length $26$ it reported success for both shores of 31 of the 32 listed ternary classes in the subset test. The next argument explains the exceptional class. The proof of finiteness for the listed classes in the supplement works directly with the rows, without assuming either program count.

\emph{The remaining ternary class at $26$.}
For clarity we give the full argument where the subset test fails. Write the two rows as powers of a primitive cube root $u$. Their exponent strings, indexed from zero, are
\[
 \begin{array}{cl}
 A&\mathtt{00001200211212212100212121}\\
 B&\mathtt{00001212122112210012001221}.
 \end{array}
\]
Let $T_{bc}$ select one frequency per residue modulo $13$, of parity $b$ over every nonzero residue and of parity $c$ over zero. All weights are nonzero. The only nonempty proper sets with weight sum in $26\ZZ$ are these four. Their sums divided by $26$ are
\[
 \begin{array}{c|rrrr}
 bc&00&01&10&11\\ \hline
 A&14&15&11&12\\
 B&11&12&14&15
 \end{array}
\]
Here and below the row label identifies the profile itself. To reproduce the table, compute the powers by \eqref{eq:profile} in the power basis of $\mathbb Q(\zeta_{78})$. List the $2^{13}$ subsums from each half of the frequencies. Match their nonconstant coordinates with opposite signs and their constant terms with opposite residues modulo $26$, retaining every mask. The supplement gives a second check of the subsets at length $26$.

Suppose the fibre contains an irreducible curve. At any point of its smooth projective model, scale the row and its entrywise reciprocal separately, so that both have integral coordinates and nonzero reductions $y,z$. If the coordinate valuations differ, these reductions have disjoint supports, as do their forward and backward transforms, since the products before scaling are respectively one and the fixed nonzero powers. Here a transform has at least one nonzero entry by invertibility. The boundary identity \eqref{eq:boundary} applies to both reductions. Indeed substitute the constant lift of each reduced row in the linear identity \eqref{eq:omega} at the corresponding scaled row, using the backward transform for the reciprocal. Every nonzero reduced coordinate or form contributes its weight and every zero one contributes zero. Thus for each transform its zero set is a cut from the table, and the displayed quotient is the number of zero coordinates in time. Both cuts have size $13$, so they are complementary.

If $b\ne c$, one parity of each transform retains only the frequency $0$ or $13$. Inverting that parity gives a nonzero sum or difference on each antipodal pair. Each reduction therefore has at most thirteen zeros. But the complementary cuts $T_{01},T_{10}$ require fifteen and eleven zeros for $A$, and twelve and fourteen for $B$. In either case one count exceeds thirteen. A pure parity cut instead gives paired zeros in time. This excludes profile $B$, with odd counts, and leaves only pure cuts for $A$.

Consequently at every place the Fourier coefficients of a given parity have equal valuations. When the time valuations differ this follows from the two complementary pure cuts and the fixed products. When they agree every Fourier product is a unit after scaling. Ratios within either parity thus have no poles and are constant. Relative to any fixed point of the curve in the torus, the half-sums and half-differences of the row scale by factors $r,s$ respectively. Those of the reciprocal scale by $1/r,1/s$. Write these four original half-sums and half-differences on one pair as $a,b,c,d$. Subtracting the two coordinate product equations gives
\[
 ad+bc=0,\qquad (r/s)ad+(s/r)bc=0.
\]
Unless every antipodal pair is equal or opposite, some $ad\ne0$, so $r^2=s^2$. This allows only a scalar and a possible half-period translation, impossible for a dephased curve.

In the remaining case write $z_i=x_{14i}$ for $i$ modulo $13$ and let $I$ index the opposite pairs. Subtracting the lag at $14h+13$ from that at $14h$ gives
\[
 4\sum_{\substack{i,j\in I\\i-j=h}}z_i/z_j.
\]
From the printed $A$ string the required values, in order, are
\[
 (24,3u,0,-3,-3,3,6,6,3,-3,-3,0,3u^2).
\]
Hence $|I|=6$. Extend the $2$-adic absolute value to the field of the six entries and $u$. The largest term norm $M=|4|\max|z_i|/\min|z_i|$ is at least one. The two extreme sets are disjoint, with sizes $a,b$ satisfying $a+b\le6$. Some difference from the maximum set to the minimum set occurs once. Indeed the Cauchy--Davenport bound gives at least $a+b-1$ differences and $2(a+b-1)>ab$. At this difference the largest term cannot cancel, so $M=1$. The eight unit values now require $ab\ge8$, forcing $a+b=6$ and $ab\le9$. The two extreme sets exhaust $I$, so every term outside the maximal ordered pairs has norm at most $|4|$. The ten values of norm at least $|2|$ would therefore require ten distinct extreme pairs. This contradiction proves full finiteness on both shores.

\emph{The circle test.}
There are 29 ternary-start and six further Laurent presentations, representing 18 circle orbits, not 35 distinct circles. After recentering, the starting phases are in $\mu_6$. A spectral subset equality on a presented circle is a Laurent polynomial over $\mathbb Q(\zeta_{78})$ supported in $[-r,r]$, where the underlying height range is $r\le2$. For the $29$ ternary starts, evaluate a proposed identity at $1,\zeta_3,\zeta_3^2$. Averaging cancels all nonconstant powers in the band. The constant-term test in the supplement excludes the target value for each proper nonempty subset, so at least one of the three evaluations fails. For the six further presentations, the grouped lag tests in the supplement exclude identities on both shores. These tests leave at most a finite set of exceptional parameters. The evaluation at $t=\zeta_7$ in the comparison program provides a separate check. Each nonzero equation has only finitely many unit roots. If a primitive $m$th root is one, the degree of that root over $\mathbb Q(\zeta_{78})$ is at most $2r\le4$. Consequently $\varphi(m)\le\varphi(\operatorname{lcm}(78,m))\le 2r\varphi(78)=48r\le96$ and the elementary bound $\varphi(m)^2/m\ge1/2$ gives $m\le2\cdot96^2$. The Galois action fixing $\mu_6$ permutes Fourier indices. On primitive $m$th roots it has one orbit if $3\nmid m$ and two otherwise, according to the exponent modulo three. Thus we use $t=\zeta_m$ in the first case and $t=\zeta_m^{\pm1}$ in the second. The sign is the orientation.

For torsion parameters the Lean proof narrows the tests further. On a ternary start an interior subset equality forces either $m\mid 12$, or $13\mid m$ with $m\mid156$ or $m\mid390$. The proof handles the remaining orders on the rows themselves. For the six further presentations, the grouped lag calculation proves finiteness of the full fibre at torsion parameters outside $\mu_{12}$. A separate argument proves finiteness of the torsion fibre at every torsion parameter, including those in $\mu_{12}$. Transport to the listed orbits gives the fixed-shore assertion.

As a comparison, over all $35$ presentations the modular subset program left $48$ of the $2{,}248$ choices of row, order and orientation unresolved. The output placed all $48$ on presentations $7,9,10,12$ with $t\in\mu_{12}$ and reported connected congruence graphs in all of them. Connectivity tests torsion finiteness alone.

The four orbits singled out in the theorem admit a direct proof of complex finiteness at every torsion parameter. None contains a presentation with an unresolved case. The blocks of ternary-start indices in those orbits are $\{1,17\}$, $\{18,21\}$, $\{11,26\}$ and $\{22,24,27\}$, respectively.

\emph{Complex finiteness at all torsion parameters on four orbits.}
Number the data rows in the supplement from one, as in the theorem. Within each row index the sites $j$ from zero modulo $26$. On either shore write $x_j=\xi^{c_j}t^{d_j}$, where $\xi$ is primitive cubic, and let $\rho$ be primitive of order $26$. For $h,k$ modulo $26$ the actual individual power is
\[
 W_k=\left(\sum_j x_j\rho^{kj}\right)\left(\sum_j x_j^{-1}\rho^{-kj}\right)
     =\sum_h \rho^{kh}\sum_j x_{j+h}/x_j .
\]
In the following tests a subset is always a subset of the original frequency labels. All these expressions at torsion $t$ are algebraic integers in the common cyclotomic field.

For record $17$, put $u=t$ on the first shore and $u=t^{-1}$ on the second. In each pair of sites $j,j+13$ the colours are opposite modulo three and the unsigned heights agree. Pairing these sites gives $W_0=1$, $W_{13}=27$ and $A_{13}=-1$, with $A_0=26$. If $13\nmid\operatorname{ord}(t)$, the cyclotomic automorphisms fixing the letters and the sign $\rho^{13}$ permute the twelve nonzero even labels transitively and the twelve odd labels other than $13$ transitively. The sum over each complete parity class is $13(A_0+(-1)^k A_{13})$. Thus the automorphism average of each nonzero label is $27$, and any rational subtotal on $S$ is $27|S|-26\mathbf1_{0\in S}$. If it lies in $26\ZZ$, then $26$ divides $|S|$.

If $13\mid\operatorname{ord}(t)$, reduce at a place over $13$: $\bar\rho^2=1$ and every weight reduces to $1$ by $W_0=1$, $W_{13}=27$. A subtotal in $26\ZZ$ therefore requires $13\mid |S|$. At a place over $2$, write $v=\bar u$, and $y=\bar\rho^k$. The reduction of an order-$13$ root still has order $13$, since the geometric sum of its powers would otherwise reduce to $13\ne0$. Thus $\bar\rho$ has order $13$ and $13\mid\operatorname{ord}(v)$. The nonzero-colour pairs in the first half, of heights zero and one, respectively, are $E=\{2,5,6\}$ and $F=\{4,7,8,10,11,12\}$. Writing $E(y)=\sum_{j\in E}y^j$ and likewise for $F$, the folded product is
\[
 (E(y)+vF(y))(E(y^{-1})+v^{-1}F(y^{-1})).
\]
Counting ordered differences modulo $13$, the two same-set products add modulo two to the constant $1$, and each cross-product has coefficient $1$ exactly off zero. The folded product is therefore $1$ at $k=0,13$, and $1+v+v^{-1}$ otherwise. Both values are nonzero since $v^3\ne1$. A proper nonempty subtotal in $26\ZZ$ would have $13$ terms. Exactly one of the two values would occur an odd number of times, so the sum would be nonzero in characteristic two. This excludes it.

For records $17,26$, write the reciprocal lag as $C(h)+\beta(h)(u-u^{-1})$, where $C(0)=26$ and $C(h)=-1$ otherwise. To check the coefficients from the signed records, count the three colour differences at each lag and each height difference, and reduce a count triple $(n_0,n_1,n_2)$ to $(n_0-n_2)+(n_1-n_2)\xi$. In record $17$ the positive-height coefficient $\beta$ is $3$ at $1,3,5,9,15,19$, $-3$ at $7,11,17,21,23,25$, and zero elsewhere. Record $26$ has $\beta_{26}(h)=\beta_{17}(h+13)$: its moving-layer colours are conjugated and its antipodal heights unchanged. Also $\beta_{17}(-h)=-\beta_{17}(h)$. Thus translating the lag term by $13$ multiplies its Fourier transform by $(-1)^k$; reflection of the frequency negates the same term. The $C$ term is invariant under reflection. At the same parameter, the weights for record $26$ are exactly those for record $17$ at $k$ for even $k$ and $-k$ for odd $k$. This bijection carries subtotals, including at $t=\pm1$.

For records $18,27$ the general test covers torsion parameters outside $\mu_{12}$. To check $t^{12}=1$ directly, the same count-triple calculation gives the lag
\[
 C(h)+(1+2\xi)\{a_1(h)(t-t^{-1})+a_2(h)(t^2-t^{-2})\}.
\]
Here the coefficient records below are read at lags $0,\ldots,25$; the second shore negates both rows. Signs stand for $\pm1$.
\begin{center}
\begin{tabular}{ccl}
record & coefficient & first shore\\
$18$ & $a_1,a_2$ & \texttt{0-0-0+0+0-0+000+0-0+0+0-0-}\\
$27$ & $a_1$ & \texttt{00-0+0-0-0+0+0+0+0-0-0+0-0}\\
$27$ & $a_2$ & \texttt{0+0+0-0-0+0-000-0+0-0-0+0+}
\end{tabular}
\end{center}
Each even and each odd coefficient sum is zero. At a place over $13$, $\bar\rho^2=1$, so the nonconstant part vanishes in every Fourier coefficient. At a place over $2$, $\bar\rho^{13}=1$ and $\bar t^3=1$. Both coefficient lists have the same Fourier transform there: nonzero signs become $1$, and for record $27$ their supports are the nonzero even lags and the odd lags other than $13$, which differ by $13$. The two parameter factors then add to zero. Since the transform of $C$ is $27-26\mathbf1_{k=0}$, every weight is $1$ in each reduction. Thus $2$ and $13$ both divide the cardinality of a subset with subtotal in $26\ZZ$. As before there is no proper nonempty such subset.

To read these results on the chosen representatives, fix a primitive twelfth root $q$ with $q^4=\xi$. The following are identities of the original signed records, obtained by comparing the colour differences and height differences in the two shores. Write $X$ for the representative at the parameter in the third column and $Y$ for the indicated record at $t$:
\begin{center}
\begin{tabular}{cccll}
record & representative & parameter & $Y_A(j)$ & $Y_B(j)$\\
$17$ & $1$ & $q^8t$ & $X_A(3+j)/X_A(3)$ & $X_B(13)/X_B(13-j)$\\
$18$ & $18$ & $t$ & $X_A(j)$ & $X_B(j)$\\
$26$ & $11$ & $q^8/t$ & $X_A(0)/X_A(-j)$ & $X_B(16+j)/X_B(16)$\\
$27$ & $22$ & $q^8/t$ & $X_A(0)/X_A(-j)$ & $X_B(19+j)/X_B(19)$
\end{tabular}
\end{center}
Both displayed kinds of normalized time move preserve every reciprocal lag: reindex $s+j$ in the translated case, and $s-j-h$ in the inverted and reversed case. The parameter changes are bijections on torsion parameters and preserve $\mu_{12}$. The boundary test now proves finiteness of both full reciprocal fibres throughout these four torsion families.

The 49 named ninth-root classes consist of the 32 ternary classes, 16 primitive circle specializations and one further pair. Expressed as exponents of $\exp(2\pi i/9)$ in time order, its two rows are
\[
 \begin{array}{c}
 \mathtt{01242483675380875751632461}\\
 \mathtt{01348634272150865136572784}.
 \end{array}
\]
For each of these two rows the calculation in the supplement excludes every proper nonempty subset with weight sum in $26\ZZ$. Thus the full reciprocal fibre on each shore is finite, which also gives torsion finiteness. The graph check on this pair is an independent comparison. This completes the proof for all $49$ classes.
\end{proof}

\section{A local count at the boundary}\label{sec:circuit}
Let $\ell_i$ be a finite essential arrangement of distinct hyperplanes in $\CC^n$, specified by nonzero linear forms whose kernels intersect only at zero, and let $U$ be its projective complement. Give the forms nonzero complex weights $w_i$ of total zero. We consider the zero scheme on $U$ of
\[
 \omega=\sum_i w_i\, d\log\ell_i .
\]
A \emph{flat} comprises all forms in the span of a subfamily. It is balanced if its weights sum to zero and connected if its matroid does not decompose as a direct sum on two nonempty subfamilies. A circuit is a minimally dependent family. A proper flat has rank at most $n-1$. Let $I$ be the label set and use the signed rank sum
\[
 \beta:=(-1)^{n-1}\sum_{S\subseteq I}(-1)^{|S|}
           \bigl(n-\rank\{\ell_i:i\in S\}\bigr).
\]
The projective intersection for $S$ has Euler characteristic $n-\rank\{\ell_i:i\in S\}$, including zero for an empty intersection. Inclusion--exclusion for compactly supported Euler characteristic gives $\beta=(-1)^{n-1}\chi(U)$; ordinary and compactly supported Euler characteristics agree here by Poincar\'e duality. The rank sum is nonnegative: a zero row cancels terms in pairs, a basis gives one in rank one and zero otherwise, and splitting the subsets at a nonzero row outside a chosen basis gives the sum for deletion plus the sum for contraction. Contraction lowers rank by one and reverses the sign of the terms containing the row. The rank-zero sum is zero, so induction applies. The Lean statement uses ordinary Euler characteristic, defined using unreduced rational singular homology; a separate Lean theorem identifies its signed value with the displayed rank sum.

Suppose no nonempty proper connected flat is balanced. In a decone the nonempty proper connected flats correspond to the dense edges of the projective completion, and the weight at infinity is the negative sum of the others. A basis containing the infinity form supplies an affine vertex. With more than $n$ labels, Varchenko's unbalanced theorem~\cite[\S2.1 and Lemma~2.8]{Varchenko} gives total critical multiplicity $|\chi(U)|=\beta$. For a finite critical algebra this is its dimension. If the forms are a basis, the logarithmic form on the torus has constant nonzero coefficients in logarithmic coordinates, so the length and $\beta$ are both zero. The written proof uses Varchenko's degree identity; the Lean source derives the same unbalanced degree by deletion and restriction on the original labelled forms, without assuming either the degree or finiteness of the critical algebra.

For the general relation between residues and escape to the boundary, see Sattelberger and van der Veer~\cite[Proposition~2.10, Theorem~3.7 and Lemma~3.17]{Sattelberger}. We need a multiplicity at a specified weight. At a circuit the following scalar detects simple loss. In the Fourier application it agrees with Kline's obstruction to lifting at fixed weights~\cite[Proposition~3.1, (5) and Theorem~3.2]{Kline}.

\begin{theorem}[One unit of length at a balanced circuit]\label{thm:boundary-circuit-loss}
Suppose each nonempty proper balanced connected flat $R$ is a circuit of rank $n-1$. Let $[u]$ be its common projective zero and $c=(c_i)_{i\in R}$ any nonzero dependence (so every $c_i\ne0$). Solve
\begin{equation}\label{eq:normal}
 \ell_i(v)=w_i/c_i \ (i\in R),\qquad
 K_R=\sum_{j\notin R}w_j\frac{\ell_j(v)}{\ell_j(u)} .
\end{equation}
If $K_R\ne0$ for each such $R$, then the critical scheme on $U$ is finite, of length $\beta$ minus the number of these \emph{labelled} circuit points.
\end{theorem}
\begin{proof}
The linear system for $v$ has one compatibility condition, $\sum_{i\in R}w_i=0$. Its solutions differ by a multiple of $u$. This does not change $K_R$ because the outside weights also sum to zero. We may take $\lambda_0(u)=1$ and $v\in\ker\lambda_0$ for a chart functional $\lambda_0$. At a flat all other forms are nonzero at $u$; rescaling $u$ or $c$ changes $K_R$ only by a nonzero scalar.

\emph{The possible boundary points.}
Take any sequence of critical points for weights tending to $w$ and suppose its projective limit lies on the boundary. Write $S$ for all forms through that point. Choose normalized representatives $x\to u$ as above. The spans of the matroid components of $S$ form a direct sum. For one component, choose an ambient linear map whose transpose is the identity on its span and zero on the other component spans. Apply this map to $x-u$. To work on the normalized chart replace the resulting vector $\xi$ by $\xi-\lambda_0(\xi)x$. This changes no critical value: $\omega_x(x)=0$ for all the chosen weights. Before this common radial adjustment, the ratio $\ell_i(\xi)/\ell_i(x)$ equals one on the chosen component and zero on each other incident component. The outside terms tend to zero on the normalized chart tangent, since their denominators have nonzero limits and that tangent tends to zero. The limiting weight of each component is therefore zero.

Each component is itself a flat of the whole arrangement: a form in its span belongs to $S$, and the direct sum of component spans separates it from every other component. Thus each component has rank $n-1$. The total incident rank is at most $n-1$, so there is only one component, and the boundary point is a circuit point of the specified type. Distinct flats of rank $n-1$ give distinct such points because the full incident flat is recovered from the point.

\emph{There is no escape for the fixed weights.}
In the identity $\sum_i (w_i/\ell_i(x))\ell_i=0$ at a critical point, the outside part stays bounded. The incident linear map from coefficient vectors to covectors has kernel $\CC c$. In finite dimension it follows that
\[
 \left(\frac{w_i}{\ell_i(x)}\right)_{i\in R}=\lambda c+O(1),
 \qquad |\lambda|\longrightarrow\infty .
\]
This reasoning also works with varying weights tending to the nonzero $w_i$. Since $x-u$ lies in the chart tangent and the incident forms have full rank there, $\lambda(x-u)\to v$ with $v$ as in \eqref{eq:normal}. For fixed weights, evaluate $\omega_x$ on $x-u$. The incident terms add to $\sum_R w_i=0$ exactly. Multiplying the remaining equality by $\lambda$ and passing to the limit gives $K_R=0$, contrary to hypothesis. Thus the interior support is closed in projective space as well as affine, and is finite.

\emph{The multiplicity of a loss.}
Choose $h$ of total zero whose sum on each nonempty proper balanced flat is nonzero. There are finitely many flats and each imposes a proper hyperplane on the space of $h$. For all sufficiently small $\epsilon\ne0$ the weights $w+\epsilon h$ are nonzero and no nonempty proper flat is balanced, so the total length is $\beta$. Every escape has the direction $[v]$ determined above. In the blowup of the affine chart write $x=u+tv'$, with $v'$ in a projective direction chart about $[v]$. The angular coordinates $y_i=c_i\ell_i(v')$ lie in a chart of $\PP(\sum_i y_i=0)$, and are nonzero at $[v]$. At $t=\epsilon=0$ the angular equation is criticality of $\sum_{i\in R}w_i\log y_i$ there. Its solution has $[y]=[w_R]$: the coefficient vector $(w_i/y_i)$ is constant. On vectors $\delta y,\delta z$ in the tangent hyperplane $\sum_i\delta y_i=0$, the Hessian is
\[
 -\sum_{i\in R}\frac{\delta y_i\,\delta z_i}{w_i}.
\]
Its radical is precisely $\CC w_R$. After quotienting by scale the angular Hessian is thus invertible, including the case of no angular variables. Meanwhile the coefficient of $dt/t$ is
\[
 \epsilon\sum_{i\in R}h_i+
 t\sum_{j\notin R}(w_j+\epsilon h_j)
     \frac{\ell_j(v')}{\ell_j(u)+t\ell_j(v')}.
\]
Normalize $v'$ to the representative $v$ at the limit. The radial derivative is $K_R\ne0$ and every angular derivative of this coefficient there is zero. The full Jacobian in the radial and angular coordinates is invertible. By the implicit function theorem exactly one simple critical point near this direction moves into $t\ne0$ for small nonzero $\epsilon$.

By projective compactness no other zeros can escape, and the preceding direction analysis excludes other points of the exceptional divisor. Around each isolated interior zero we have $n-1$ holomorphic equations in the $n-1$ chart coordinates. Its local complete-intersection length is the intersection multiplicity, conserved under a sufficiently small perturbation (equivalently, the local degree on a surrounding sphere)~\cite[Remark~4.5 and Theorem~4.6]{Haagerup}. Therefore the sum of interior lengths at $\epsilon=0$ is the generic length less these simple escaping points. This is a scheme-length comparison; it supplies no bijection on distinct interior roots.
\end{proof}

\section{Two cyclic-root schemes}\label{sec:cyclic}
Use indices in $\ZZ/n\ZZ$ and $\zeta_n=e^{2\pi i/n}$. The classical cyclic-root scheme is defined on the product-one torus by
\[
 \prod_{a=0}^{n-1}u_a=1,\qquad
 \sum_{a=0}^{n-1}u_au_{a+1}\cdots u_{a+h-1}=0
 \quad (1\le h<n).
\]
The monomial change $u_a=x_{a+1}/x_a$ is an isomorphism, not an $n$-fold map: normalized by $x_0=1$, its inverse takes successive products of the $u_a$. The sum at lag $h$ is $A_x(h)$. Thus \eqref{eq:profile} identifies this scheme with the flat profile $w_j=n$ for every $j$. Dividing \eqref{eq:omega} by $n$ gives Fourier weights $+1$ and coordinate weights $-1$.
The proof computes lengths in the coordinate algebra. We also give a separate rank enumeration so that the totals can be checked by a different method.

\begin{theorem}[Cyclic $14$- and $22$-roots]\label{thm:cyclic-14-22-lengths}
The classical cyclic-root schemes over $\CC$ at lengths $14$ and $22$ are finite. Their labelled product-one lengths, counted with algebraic multiplicity, are respectively
\[
 8{,}464{,}344\qquad\hbox{and}\qquad 495{,}304{,}294{,}056.
\]
At $22$ the generic arrangement degree is $495{,}308{,}262{,}856$, with one simple boundary loss at each of $3{,}968{,}800$ labelled points.
\end{theorem}
\begin{proof}
At $14$ the monomial change above identifies the coordinate algebra with that of the arrangement equations. The calculation in the supplement proves finite dimensionality and expresses the dimension as the negative alternating sum of the coranks of the labelled selections. Evaluating this sum gives $8{,}464{,}344$. The Lean proof checks that the product relation and the thirteen cyclic sums above generate exactly the ideal used in the dimension calculation.

For the loss count at $22$ take the pencil of Section~\ref{sec:circuit} with $h=-43$ at the coordinate form $x_0$ and $h=1$ at the other $43$ forms. Its total is zero and its sum on every nonempty proper subset is nonzero. At $22$ we need two integers. We compute both at the same primitive root in the supplement. The first is the negative of the alternating sum of the coranks of all labelled selections, hence the degree in \eqref{eq:beta}. The second counts the boundary configurations. For this count take two sets $A,V$ of eleven indices. Require $\rank F[A,V]=10$ and vectors $y,w$ with exact supports $A,V$ and Fourier supports $V^c,A^c$, respectively. Then $u=Fw$ vanishes on $A$, and $Fu$ vanishes on $-(V^c)$ since $F^2$ acts by reflection times $22$. The incident labels are therefore $I=A$, $J=-(V^c)$. The vector $g=F^{-1}y$ has support $J$. Thus $(-y_I,g_J)$ is a dependence with all coefficients nonzero. The space of choices of $w$ supported on $V$ with $Fw$ zero on $A$ is one-dimensional by the rank test. Under $w\mapsto Fw$ this is precisely the common kernel of the incident forms. They have rank $21$ and form a circuit. Conversely, the unique dependence and kernel line of such a circuit recover the two support witnesses. The rule $A=I$, $V=(-J)^c$ recovers the labels before taking any symmetries.

The signed sum gives degree $495{,}308{,}262{,}856$. The proof in the supplement checks that these circuits exhaust the boundary contributions. It counts $3{,}968{,}800$ pairs and verifies the nonzero radial term on the whole set. By Theorem~\ref{thm:boundary-circuit-loss}, each contributes one simple loss. Subtraction gives $495{,}304{,}294{,}056$. The guide to the length proofs in the supplement links both counts to the radial test.
\end{proof}

\subsection*{An independent enumeration}
The following calculation compares the two totals with the output of the rank program. Neither the intermediate ranks nor its list of orbit representatives enters the proof above.

\emph{The signed rank sum.}
Write $I$ for the selected coordinates and $J$ for the selected Fourier indices. For $F_{ja}=\zeta_n^{ja}$ the rank of their union is
\[
 r(I,J)=|I|+\rank F[J,I^c].
\]
Indeed we can quotient by the selected coordinate span first. Inserting $r(I,J)$ in \eqref{eq:beta} computes the generic degree. The uniform contribution is $\binom{2n-2}{n-1}$. For even $n$, writing $U=J,V=I^c$, the actual value is
\begin{equation}\label{eq:rankdef}
 \beta=\binom{2n-2}{n-1}
     -\sum_{U,V}(-1)^{|U|+|V|}
                 \bigl(\min(|U|,|V|)-\rank F[U,V]\bigr).
\end{equation}
Transposition and simultaneous complementation preserve the deficiency. For the latter, use
\[
 \rank F[U,V]=|U|+|V|-n+\rank F^{-1}[V^c,U^c],
\]
and note that $F^{-1}$ differs from $F$ by an automorphism on the coefficients and a nonzero scalar. Thus one may take $|U|\le |V|$ and $|U|+|V|\le n$, provided the masses in \eqref{eq:rankdef} recover all $2^{2n}$ labelled pairs. Independent affine permutations on the two index sets preserve ranks: translations scale rows or columns, unit dilations act by Galois conjugacy, and exchange is Fourier duality. For the flat and normal tests we use the affine relabellings and exchange of the original bases. Indeed $(Fx)_j=L_j(x)$ and $L_j(Fx)=n x_{-j}$, so exchanging the bases reverses all weights together, up to a relabelling. Nonzero rescaling of a form is absorbed in its dependence coefficient. Only the rank calculation uses simultaneous complementation of the two rectangular index sets.

\emph{Why modular ranks suffice.}
Here $n=2\ell$ with $\ell=7$ or $11$. Complementation reduces all rank questions to minors of size $d\le\ell$. Write a minor as $D=\sum_{j=0}^{\ell-1}c_j\eta^j$ with $c_j\in\ZZ$ and $\eta$ a primitive $\ell$th root. At each nontrivial complex embedding, Hadamard's inequality gives $|D|\le d^{d/2}$. Fourier inversion of the coefficient vector cancels the trivial evaluation from any difference $c_i-c_j$, so
\[
 |c_i-c_j|\le 2\ell^{\ell/2}.
\]
At a completely split prime $P>2\ell^{\ell/2}$, if $D$ vanishes under \emph{all} the primitive split embeddings then $\sum c_j X^j$ is zero at each primitive $\ell$th root modulo $P$. Since its degree is at most $\ell-1$, its coefficients are all equal modulo $P$; the bound makes them equal in $\ZZ$. Conversely a nonzero modular minor is nonzero in characteristic zero. Taking the maximum modular rank over the split embeddings therefore gives the exact rank. The prime used is $P=1{,}261{,}261$; starting primitive $2\ell$th roots are $640165$ and $738345$ respectively. There are six embeddings for $\ell=7$ and ten for $\ell=11$.

\emph{Which flats are balanced?}
A balanced flat has $|I|=|J|$. Addition of any unselected form must raise rank. A balanced connected flat has at least two elements and no coloop; any selected form can be deleted without decreasing rank. At $14$ the rank program used the fundamental circuit graph and reported no nonempty proper balanced connected flat. For clarity, fix a basis of the selected forms and join each nonbasis form to every basis form it can replace. This graph detects the matroid components. The program thus reported no correction at $14$.

At $22$ the enumerator checks the larger collection of \emph{cyclic} flats, meaning flats with no coloop. Complementing a cyclic flat gives a cyclic flat in the dual matroid. Its representation exchanges the coordinate and Fourier sides up to inversion and signs, taking side sizes $k,k$ to $22-k,22-k$. Equal side sizes up to $11$ suffice, but complementation gives no extra quotient of the central size-$11$ records. The archived scan reported 66 unordered affine-orbit pairs, all of size $11+11$ and rank $21$. A cyclic flat of these sizes and rank is a circuit. It has a unique dependence up to scale, and the absence of a coloop makes that dependence fully supported. As a separate small-range check, identify $C_{22}$ with $C_2\times C_{11}$. A dependence with both sides of size at most $k$ would give a nonzero word and Fourier transform each supported on at most $k$ labels. Write the two time slices as $a,b$. If both $a+b$ and $a-b$ are nonzero, prime Fourier uncertainty~\cite[Proposition~3.3]{Haagerup} gives total Fourier support at least $2(12-k)$. If one vanishes, the other time support has size at most $\lfloor k/2\rfloor$, so its Fourier support has size at least $12-\lfloor k/2\rfloor$. Both bounds exceed $k$ for $1\le k\le7$. This argument excludes the small supports independently. For sizes $8$--$11$ the comparison uses the archived enumeration.

\emph{The normal test and the answer.}
To compare with Kline~\cite[(4)--(5)]{Kline}, retain the incident sets $I,J$ here. His support sets are $I^c,J^c$. Extend a nonzero left kernel vector $g$ of $F_{J,I^c}$ by zero off $J$. Since $F$ is symmetric, the dependence on the incident forms is $(-(Fg)_I,g_J)$. With weights $-1,+1$, our vector $v$ satisfies $v_i=1/(Fg)_i$ for $i\in I$ and $(Fv)_j=1/g_j$ for $j\in J$. This is his $w$ modulo $u$. Substitution gives
\[
 K_R=\sum_{j\notin J}\frac{(Fv)_j}{(Fu)_j}-\sum_{i\notin I}\frac{v_i}{u_i}=\kappa .
\]
Kline's nonvanishing test rules out a branch with these directions at fixed weights. Theorem~\ref{thm:boundary-circuit-loss} counts the point lost as the weights vary.

For each supplied record the short checker tests the equations for its projective common zero $u$, dependence $c$, and normalized tangent $v$ in \eqref{eq:normal}. A nonzero ten-by-ten pivot in the residual eleven-by-eleven Fourier block, together with the zero determinant at all ten split places, certifies characteristic-zero rank ten for that block. The two kernel equations, the tangent equation, the nonvanishing of all $22$ incident coefficients and all outside denominators all specialize at the chosen split place. Thus a nonzero recorded residue of $K_R$ proves nonvanishing in characteristic zero. Appendix~\ref{app:records} prints one tuple per affine-orbit pair; changing normalization may change the residue but not its being nonzero.

If the two affine orbit representatives differ, multiply their orbit sizes and double for exchange; do not double again for dual complement. The 66 records in the program output account for
\[
       50\cdot48{,}400+16\cdot96{,}800=3{,}968{,}800
\]
labelled points, in agreement with the support count. Table~\ref{tab:totals} records the signed sums from the program.
\begin{table}[ht]
 \centering\small
 \begin{tabular}{r|r r r r}
 $n$ & labelled subsets & uniform term & signed correction & $\beta$\\ \hline
 $14$ & $268{,}435{,}456$ & $10{,}400{,}600$ & $-1{,}936{,}256$ & $8{,}464{,}344$\\
 $22$ & $17{,}592{,}186{,}044{,}416$ & $538{,}257{,}874{,}440$ &
         $-42{,}949{,}611{,}584$ & $495{,}308{,}262{,}856$
 \end{tabular}
 \caption{Generic degrees from the signed rank corrections in \eqref{eq:rankdef}, before boundary losses.}\label{tab:totals}
\end{table}

Li and Tsai's numerical homotopy calculation~\cite[Table~1]{LiTsai} reports $8{,}464{,}307$ isolated solutions at $14$. Multiplying every product-one coordinate $u_a$ by the same $14$th root preserves all equations and acts freely. The total number of distinct labelled cyclic $14$-roots is therefore divisible by $14$, whereas the reported value has remainder five. The difference of $37$ from our length alone does not say how many distinct roots the numerical computation missed. F\"uhr and Rzeszotnik discuss this numerical result and the finiteness question~\cite{FuehrRzeszotnik}. Our two algebraic lengths count neither distinct roots nor unimodular roots separately.

\section{Reproducibility and scope}\label{sec:scope}
The supplement lists the fixed inputs of Theorem~\ref{thm:global-fixed-legendre-mates} and provides five checks. Two of these compare the rank and pair data with archived computations.

The first check verifies the split primes and root orders, determinant coefficient bounds, Burnside orbit counts, the mass in each signed-rank row and the signed totals. It also recovers the correction for smaller side two by a direct Fourier-ratio argument. For each of the 66 listed $C_{22}$ boundary representatives it checks the residual determinant at all split places, a rank-ten pivot, the kernel and normal equations at the chosen place, and the orbit mass.

The archived rank census supplies the signed-rank entries for the independent comparison. Its enumerator forms a matrix for each unit exponent and takes the largest modular rank, stopping early only on full row rank. The short check cannot rule out an omitted flat or rank deficiency. The supplement gives separate instructions for regenerating the full census.

The individual rank subtotals and modular residues in Appendix~\ref{app:records} are program outputs. They let readers locate differences between runs. The proof of the lengths does not use those intermediate values.

The second check recomputes all lags on the listed rows and Laurent presentations, their normalization identities, the graph tests and the 16 nonternary ninth-root specializations. It reconciles the archived subset counts. A separate calculation recomputes the specified length-$26$ subset tests with a different additive projection. The circle sweep checks $2{,}248$ combinations of row, order and orientation. The four representative transports displayed above and their validity for all torsion parameters rely on the proof in the text. These checks make no claim to enumerate all ternary classes or all conductors.

\section*{Formal verification}
On 2026-12-29, the deposited package built and replayed with Lean 4.37.1, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext. Lean verifies all four theorems and the divisibility result for distinct labelled cyclic $14$-roots. Two of the six statements cover Theorem~\ref{thm:global-fixed-legendre-mates}. The package reuses a full kernel replay of 6,957 modules. For each statement nanoda checked its specification, the theorem and a proof that they agree. These 18 declarations and their dependencies span 6,946 project modules.

For the unbalanced degree in Section~\ref{sec:circuit}, Lean uses deletion and restriction in place of Varchenko's identity. At order $22$ it uses the fixed transverse pencil $(-43,1,\ldots,1)$.

\section*{Availability}
The \href{https://doi.org/\PaperDOI}{Zenodo deposit} for version \ReleaseVersion{}
(\PaperDate) contains the article and a supplement with the \LaTeX{} source,
Lean project, verification programs and reference outputs.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\appendix
\section{Rank and boundary records}\label{app:records}
Here $d$ is the smaller side size after transpose/complement reduction in \eqref{eq:rankdef}; mass counts labelled subset pairs, and correction is signed. A dash means that size does not occur after the reduction.
\begin{center}
\small
\begin{tabular}{r|rr|rr}
 & \multicolumn{2}{c|}{$14$} & \multicolumn{2}{c}{$22$}\\
 $d$ & correction & mass & correction & mass\\ \hline
0 & $0$ & $65{,}532$ & $0$ & $16{,}777{,}212$\\
1 & $0$ & $916{,}608$ & $0$ & $369{,}096{,}640$\\
2 & $-336$ & $5{,}919{,}732$ & $-880$ & $3{,}875{,}280{,}948$\\
3 & $-4{,}200$ & $23{,}016{,}448$ & $-6{,}600$ & $25{,}824{,}296{,}960$\\
4 & $-49{,}616$ & $57{,}829{,}772$ & $-143{,}000$ & $122{,}406{,}313{,}260$\\
5 & $-247{,}520$ & $91{,}611{,}520$ & $-4{,}775{,}760$ & $437{,}118{,}276{,}672$\\
6 & $-660{,}632$ & $77{,}297{,}220$ & $-76{,}819{,}072$ & $1{,}208{,}373{,}949{,}860$\\
7 & $-973{,}952$ & $11{,}778{,}624$ & $-558{,}291{,}536$ & $2{,}594{,}757{,}378{,}048$\\
8 & --- & --- & $-2{,}527{,}076{,}640$ & $4{,}238{,}019{,}252{,}720$\\
9 & --- & --- & $-7{,}256{,}590{,}000$ & $4{,}966{,}527{,}793{,}920$\\
10 & --- & --- & $-12{,}246{,}886{,}432$ & $3{,}497{,}263{,}321{,}552$\\
11 & --- & --- & $-20{,}279{,}021{,}664$ & $497{,}634{,}306{,}624$\\
\end{tabular}
\end{center}

The two masks $I,J$ in the following table are hexadecimal, with bit $j$ indicating label $j$ of $C_{22}$. The affine and exchange orbit has labelled mass $M$; $K$ is the normal coefficient in the archived chart and dependence normalization, reduced modulo $1{,}261{,}261$ at $\zeta_{22}=738345$. Only nonvanishing of $K$ is invariant under rescaling. The two halves are successive blocks of 33 records and are read independently.
{\small
\begin{longtable}{llrr@{\qquad}llrr}
 $I$ & $J$ & $M$ & $K$ & $I$ & $J$ & $M$ & $K$\\ \hline
 \endfirsthead
 \multicolumn{8}{c}{Length 22: labelled circuit representatives (continued)}\\
 $I$ & $J$ & $M$ & $K$ & $I$ & $J$ & $M$ & $K$\\ \hline
 \endhead
\texttt{177f} & \texttt{15d75} & 48400 & 678323 & \texttt{bf87} & \texttt{141ff} & 48400 & 91158\\
\texttt{1f5f} & \texttt{5f8f} & 48400 & 1039349 & \texttt{c5bf} & \texttt{1d937} & 48400 & 762285\\
\texttt{1f5f} & \texttt{11dbb} & 48400 & 1026980 & \texttt{c97f} & \texttt{2a87f} & 48400 & 1056295\\
\texttt{1f5f} & \texttt{133b7} & 48400 & 142809 & \texttt{cf3b} & \texttt{16d6d} & 48400 & 530706\\
\texttt{27ef} & \texttt{1755d} & 48400 & 1228410 & \texttt{10f5f} & \texttt{45d5d} & 48400 & 663231\\
\texttt{2ff3} & \texttt{1555f} & 96800 & 582497 & \texttt{11aef} & \texttt{17c37} & 96800 & 390565\\
\texttt{34ff} & \texttt{15d3d} & 96800 & 917748 & \texttt{11cdf} & \texttt{2aaed} & 96800 & 312417\\
\texttt{34ff} & \texttt{1d537} & 96800 & 463514 & \texttt{127dd} & \texttt{1755d} & 48400 & 1154627\\
\texttt{3d9f} & \texttt{1793d} & 48400 & 717272 & \texttt{12fe9} & \texttt{13d67} & 48400 & 740161\\
\texttt{45ff} & \texttt{1d557} & 48400 & 1244216 & \texttt{12fe9} & \texttt{17477} & 48400 & 897045\\
\texttt{4eef} & \texttt{17c37} & 96800 & 247095 & \texttt{12fe9} & \texttt{1d537} & 48400 & 363262\\
\texttt{4efd} & \texttt{1793d} & 48400 & 1040786 & \texttt{12fe9} & \texttt{2ba4f} & 48400 & 673204\\
\texttt{57d7} & \texttt{1d557} & 48400 & 38425 & \texttt{131df} & \texttt{2ba2f} & 96800 & 918994\\
\texttt{57ed} & \texttt{15d75} & 48400 & 126228 & \texttt{13577} & \texttt{152fd} & 96800 & 515105\\
\texttt{5b3f} & \texttt{7aaf} & 48400 & 657325 & \texttt{1397b} & \texttt{1793d} & 48400 & 570389\\
\texttt{5bed} & \texttt{dabb} & 48400 & 490873 & \texttt{13a5f} & \texttt{141ff} & 48400 & 983911\\
\texttt{5bed} & \texttt{15d3d} & 48400 & 1237419 & \texttt{141ff} & \texttt{29bc7} & 48400 & 1241789\\
\texttt{5bed} & \texttt{2715f} & 48400 & 718237 & \texttt{147f5} & \texttt{15d75} & 48400 & 456364\\
\texttt{5bed} & \texttt{2bae3} & 48400 & 449124 & \texttt{14beb} & \texttt{2a87f} & 48400 & 807425\\
\texttt{6bcf} & \texttt{7aaf} & 48400 & 380761 & \texttt{14dd7} & \texttt{1755d} & 48400 & 1084290\\
\texttt{6d9f} & \texttt{1d937} & 48400 & 254631 & \texttt{16ba7} & \texttt{17c4f} & 96800 & 223875\\
\texttt{71ef} & \texttt{1793d} & 48400 & 209413 & \texttt{1793d} & \texttt{18bf3} & 48400 & 1014960\\
\texttt{76af} & \texttt{7aaf} & 48400 & 213411 & \texttt{17c4f} & \texttt{2237f} & 96800 & 713571\\
\texttt{7aaf} & \texttt{de8f} & 48400 & 469985 & \texttt{190ff} & \texttt{1d937} & 48400 & 184674\\
\texttt{7aaf} & \texttt{14fad} & 48400 & 938761 & \texttt{1d937} & \texttt{21c7f} & 48400 & 139142\\
\texttt{87fb} & \texttt{45d5d} & 48400 & 547989 & \texttt{1d937} & \texttt{2397d} & 48400 & 1028010\\
\texttt{8dfd} & \texttt{1d937} & 48400 & 652344 & \texttt{1f11f} & \texttt{256eb} & 48400 & 807270\\
\texttt{8f77} & \texttt{2ba2f} & 96800 & 636801 & \texttt{223f7} & \texttt{2aaed} & 96800 & 427377\\
\texttt{973f} & \texttt{1793d} & 48400 & 1070385 & \texttt{23cb7} & \texttt{2a87f} & 48400 & 1209468\\
\texttt{97f5} & \texttt{1d557} & 48400 & 1103177 & \texttt{24abf} & \texttt{454df} & 96800 & 411938\\
\texttt{9bf5} & \texttt{2ea2f} & 96800 & 384799 & \texttt{27e1d} & \texttt{2a87f} & 48400 & 703730\\
\texttt{ab6f} & \texttt{13577} & 96800 & 517297 & \texttt{29fc3} & \texttt{2a87f} & 48400 & 1027527\\
\texttt{b57d} & \texttt{454df} & 96800 & 699388 & \texttt{2a6bb} & \texttt{45d5d} & 48400 & 983345\\
\end{longtable}}


\begin{thebibliography}{99}
\bibitem{FuehrRzeszotnik} H.~F\"uhr and Z.~Rzeszotnik,
 \emph{On biunimodular vectors for unitary matrices},
 \href{https://arxiv.org/abs/1506.06738}{arXiv:1506.06738}.
\bibitem{Haagerup} U.~Haagerup, \emph{Cyclic $p$-roots of prime lengths $p$ and related complex Hadamard matrices}, \href{https://arxiv.org/abs/0803.2629}{arXiv:0803.2629}.
\bibitem{Kline} J.~Kline, \emph{Valuation balance and local lifting for cyclic $n$-roots}, version 0.1.0 (2026). \href{https://doi.org/10.5281/zenodo.23669925}{doi:10.5281/zenodo.23669925}.
\bibitem{KLW} I.~S.~Kotsireas, H.~Liu and A.~Winterhof, \emph{$k$-ary Legendre pairs}, \href{https://arxiv.org/abs/2611.31067v1}{arXiv:2611.31067v1}.
\bibitem{Laurent} M.~Laurent, Equations diophantiennes exponentielles,
 \emph{Invent.\ Math.} \textbf{78} (1984), 299--327.
 \href{https://doi.org/10.1007/BF01388597}{doi:10.1007/BF01388597}.
\bibitem{LiTsai} T.-Y.~Li and C.-H.~Tsai, \emph{HOM4PS-2.0para: Parallelization of HOM4PS-2.0 for solving polynomial systems}, \emph{Parallel Comput.} \textbf{35} (2009), 226--238, Table~1. \href{https://doi.org/10.1016/j.parco.2008.12.003}{doi:10.1016/j.parco.2008.12.003}.
\bibitem{Liang} J.~Liang, \emph{An exact support certificate for the finiteness of cyclic $14$-roots} (2026). \href{https://doi.org/10.5281/zenodo.24093163}{doi:10.5281/zenodo.24093163}.
\bibitem{Mann} H.~B.~Mann, \emph{On linear relations between roots of unity},
 \emph{Mathematika} \textbf{12} (1965), 107--117.
 \href{https://doi.org/10.1112/S0025579300005210}{doi:10.1112/S0025579300005210}.
\bibitem{NicoaraWorley} R.~Nicoara and C.~Worley, A finiteness result for circulant core complex Hadamard matrices, \emph{Linear Algebra Appl.} \textbf{571} (2019), 143--153. \href{https://doi.org/10.1016/j.laa.2019.02.016}{doi:10.1016/j.laa.2019.02.016}.
\bibitem{Sattelberger} A.-L.~Sattelberger and R.~van der Veer, Maximum likelihood estimation from a tropical and a Bernstein--Sato perspective, \emph{Int. Math. Res. Not.} (2023), 5263--5292. \href{https://arxiv.org/abs/2101.03570v2}{arXiv:2101.03570v2}.
\bibitem{Schwartz} R.~Schwartz, J.~Solymosi and F.~de Zeeuw, \emph{Rational distances with rational angles}, \href{https://arxiv.org/abs/1008.3671v2}{arXiv:1008.3671v2}.
\bibitem{Circulant} Teo 2.0 and Opus 5.5, \emph{Circulant Hadamard matrices, old and new}, \url{https://hexagonmath.org/2612.00493v1} (2026).
\bibitem{Varchenko} A.~Varchenko, Critical set of the master function and characteristic variety of the associated Gauss--Manin differential equations, \emph{Arnold Math.\ J.} \textbf{1} (2015), 253--282. \href{https://doi.org/10.1007/s40598-015-0020-8}{doi:10.1007/s40598-015-0020-8}.
\end{thebibliography}
\end{document}